\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\usepackage{fancyvrb}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\val}{\operatorname{val}}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\sco}{\operatorname{sc}}

\title{The state complexity of $mX+r$ for digit-counting sets:\\ a conjecture of Charlier, Cisternino and Massuir}
\author{Yufeng Liu\\ Hokkaido University\\ \texttt{yufengliu2025@gmail.com}}
\date{December 2, 2026}
\begin{document}
\maketitle
\begin{abstract}
For an integer base $b\ge2$, a digit $c$, an integer $M\ge2$ and a remainder $R\in\{0,\dots,M-1\}$, let $X_{b,c,M,R}$ be the set of natural numbers whose base-$b$ expansion contains the digit $c$ a number of times congruent to $R$ modulo $M$. Charlier, Cisternino and Massuir determined the state complexity of $m\mathcal T+r$ ($0\le r<m$) for the Thue--Morse set $\mathcal T$ in bases $2^p$, and conjectured that for a prime-power base $b=q^p$ the state complexity of $mX_{b,c,M,R}+r$ equals $Mk+\lceil z/p\rceil$, where $m=kq^z$ and $\gcd(k,q)=1$. We prove that for every base $b\ge2$, every nonzero digit $c$ and every $m=kb^z$ with $\gcd(k,b)=1$, the state complexity of $mX_{b,c,M,R}+r$ is $Mk+z$ for all $0\le r<m$. This settles the conjecture for prime bases and for prime-power bases $q^p$ with $p\mid z$, in both cases for nonzero digits. We also give explicit counterexamples to the conjectured formula: one with $c=0$, $b=2$, $M=2$, $R=0$, $m=1$, $r=0$, and one with $b=4$, $c=1$, $M=2$, $R=0$, $m=2$, $r=0$. All theorems stated below are formalized in Lean~4 and checked by the Lean kernel.
\end{abstract}

\section{Introduction}

Fix an integer base $b\ge2$ and the alphabet $A_b=\{0,1,\dots,b-1\}$. For a word $w=w_{\ell-1}\cdots w_0\in A_b^*$ let $\val_b(w)=\sum_{j=0}^{\ell-1} w_jb^j$, read with the most significant digit first and with leading zeros allowed. For $n\ge1$, $\rep_b(n)$ is the base-$b$ expansion of $n$ without leading zeros, and $\rep_b(0)$ is the empty word. For a set $Y\subseteq\mathbb N$ the language $\val_b^{-1}(Y)=0^*\rep_b(Y)$ is the set of all words whose value lies in $Y$. When this language is regular, the \emph{state complexity} $\sco_b(Y)$ is the number of its left quotients $w^{-1}\val_b^{-1}(Y)=\{v: wv\in\val_b^{-1}(Y)\}$, which is the number of states of its minimal complete deterministic automaton.

For a word $w\in A_b^*$ and a digit $c\in A_b$, let $|w|_c$ be the number of occurrences of $c$ in $w$. For a digit $c\in A_b$, an integer $M\ge2$ and $R\in\{0,\dots,M-1\}$ put
\[
X_{b,c,M,R}=\{n\in\mathbb N:\ |\rep_b(n)|_c\equiv R\pmod M\}.
\]
The Thue--Morse set $\mathcal T$ is $X_{2,1,2,0}$. Charlier, Cisternino and Massuir \cite{ccm} computed the state complexity of $m\mathcal T+r$ in every base $2^p$: it is $2k+\lceil z/p\rceil$ when $m=k2^z$ with $k$ odd. In Section~9 of \cite{ccm} (Section~10 of arXiv:1910.08543, and \S3.9 of Massuir's thesis \cite{massuir}) they wrote:

\begin{quote}
Nevertheless, we conjecture that the phenomenon described in this work for the Thue--Morse set also appears for all $b$-recognizable sets of the form $X_{b,c,M,R}=\{n\in\mathbb N: |\rep_b(n)|_c\equiv R \pmod M\}$ where $b$ is an integer base, $c$ is any digit in $A_b$, $M$ is an integer greater than or equal to $2$ and $R$ is any possible remainder in $[\![0,M-1]\!]$. More precisely, we conjecture that whenever the base $b$ is a prime power, i.e. $b=q^p$ for some prime $q$, then the state complexity of $mX_{b,c,M,R}+r$ is given by the formula $Mk+\lceil z/p\rceil$ where $k$ is the part of the multiple $m$ that is prime to the base $b$, i.e. $m=kq^z$ with $\gcd(k,q)=1$. [\ldots]
\end{quote}

Throughout, as in \cite{ccm}, we assume $m\ge1$ and $0\le r\le m-1$. The thesis illustrates the conjecture with $b=3$, $c=2$, $M=3$, $R=0$, $m=2$, $r=0$, where the predicted value is $3\cdot2+0=6$.

Our main result covers every base, with the exponent of $b$ itself in place of the exponent of $q$.

\begin{theorem}\label{main}
Let $b\ge2$, $c\in\{1,\dots,b-1\}$, $M\ge2$ and $0\le R<M$. Let $m=kb^z$ with $k\ge1$, $z\ge0$ and $\gcd(k,b)=1$, and let $0\le r<m$. Then
\[
\sco_b\bigl(mX_{b,c,M,R}+r\bigr)=Mk+z .
\]
\end{theorem}

When $b=q^p$ and $p\mid z$, the number $m=kq^z=k\,b^{z/p}$ has exactly the form of Theorem~\ref{main}, and $z/p=\lceil z/p\rceil$; note that $\gcd(k,b)=1$ because $\gcd(k,q)=1$. When $b$ is prime, every $m\ge1$ has this form. Hence:

\begin{corollary}\label{cor}
Let $q$ be a prime, $p\ge1$, $b=q^p$, $c\in\{1,\dots,b-1\}$, $M\ge2$, $0\le R<M$, $m=kq^z$ with $\gcd(k,q)=1$, and $0\le r<m$. If $p\mid z$, then $\sco_b(mX_{b,c,M,R}+r)=Mk+\lceil z/p\rceil$. In particular the conjecture holds for every prime base and every nonzero digit.
\end{corollary}

The two hypotheses that Corollary~\ref{cor} adds to the conjecture, $c\ne0$ and $p\mid z$, cannot simply be dropped.

\begin{proposition}\label{counter}
\begin{enumerate}
\item[(a)] For $b=2$, $c=0$, $M=2$, $R=0$, $m=1$, $r=0$ the conjectured value is $2$, but $\sco_2(X_{2,0,2,0})\ne2$.
\item[(b)] For $b=4=2^2$, $c=1$, $M=2$, $R=0$, $m=2$, $r=0$ the conjectured value is $2\cdot1+\lceil1/2\rceil=3$, but $\sco_4(2X_{4,1,2,0})\ne3$.
\end{enumerate}
\end{proposition}

The proofs of (a) and (b) exhibit three and four pairwise distinct left quotients, respectively. A direct minimization of the corresponding automata gives the exact values $3$ and $4$; these two values were computed but are not part of the formal proof.

In the case $c=0$ the leading zeros of a word are not part of the expansion of its value, so a word that has read only zeros must be remembered separately; this is the source of the extra state in~(a). In~(b) the expansion of $m$ is not aligned with the base: the Thue--Morse theorem of \cite{ccm} counts digits in base $2$ while reading in base $2^p$, and for that set the formula $2k+\lceil z/p\rceil$ is correct, but for $X_{4,1,2,0}$, which counts base-$4$ digits, it is not. We do not know a closed formula for the remaining cases ($c=0$, or $b=q^p$ with $p\ge2$ and $p\nmid z$). Numerically, the value in these cases can depend on $r$: for $b=4$, $c=1$, $M=2$, $R=0$ and $m=6$ the value is $8$ for $r\in\{1,4\}$ and $9$ for $r\in\{0,2,3,5\}$.

Theorem~\ref{main} is proved in Section~\ref{sec:proof} by elementary arithmetic on the values of prefixes; we do not build the product automata of \cite{ccm}. Section~\ref{sec:counter} proves Proposition~\ref{counter}, and Section~\ref{sec:lean} describes the formalization.

\section{Proof of Theorem~\ref{main}}\label{sec:proof}

In this section $b,c,M,R,k,z,m,r$ are as in Theorem~\ref{main}; write $T=mX_{b,c,M,R}+r$ and $L=\val_b^{-1}(T)$, and let $a\bmod d$ denote the least nonnegative remainder in $\{0,\dots,d-1\}$. For $n\in\mathbb N$ let $\chi(n)\in\{0,\dots,M-1\}$ be the residue of $|\rep_b(n)|_c$ modulo $M$. Since $0\le r<m$,
\begin{equation}\label{memT}
N\in T\iff N\bmod m=r\ \text{ and }\ \chi(\lfloor N/m\rfloor)=R .
\end{equation}
For a word $w$ with $n=\val_b(w)$ and a word $v$ of length $\ell$ with $e=\val_b(v)<b^\ell$ we have $\val_b(wv)=nb^\ell+e$. Thus $w^{-1}L$ depends only on $n$, and $v\in w^{-1}L$ iff $nb^\ell+e\in T$. We write $Q(n)$ for this quotient.

\begin{lemma}[block additivity]\label{block}
If $0\le u<b^s$, then $\chi(ab^s+u)\equiv\chi(a)+\chi(u)\pmod M$.
\end{lemma}

\begin{proof}
For $a\ge1$, $\rep_b(ab^s+u)=\rep_b(a)\,0^{s-|\rep_b(u)|}\rep_b(u)$. The digit $c$ is nonzero, so the inserted zeros do not count. For $a=0$ the claim is trivial.
\end{proof}

This is one place where $c\ne0$ is used; others are the attainability of every residue of $\chi$ and the lower bound below.

\begin{lemma}\label{split}
If $N=m\,Yb^s+D$ with $0\le D<mb^s$, then $N\in T$ if and only if $D\bmod m=r$ and $\chi(Y)+\chi(\lfloor D/m\rfloor)\equiv R\pmod M$.
\end{lemma}

\begin{proof}
We have $N\bmod m=D\bmod m$ and $\lfloor N/m\rfloor=Yb^s+\lfloor D/m\rfloor$ with $\lfloor D/m\rfloor<b^s$. Apply \eqref{memT} and Lemma~\ref{block}.
\end{proof}

For $0\le\ell\le z$ write $\rho_\ell=\lfloor r/b^\ell\rfloor$, and let $P_\ell(n)$ be the statement $nb^\ell+(r\bmod b^\ell)\in T$. In words, $P_\ell(n)$ says that $Q(n)$ contains the word of length $\ell$ formed by the last $\ell$ base-$b$ digits of $r$, padded on the left with zeros.

\begin{lemma}[short suffixes]\label{short}
Let $\ell\le z$ and $0\le e<b^\ell$. If $nb^\ell+e\in T$, then $e=r\bmod b^\ell$, so $P_\ell(n)$ holds.
\end{lemma}

\begin{proof}
Since $b^\ell\mid m$, reducing $nb^\ell+e\equiv r\pmod m$ modulo $b^\ell$ gives $e\equiv r\pmod{b^\ell}$.
\end{proof}

\begin{lemma}[long suffixes]\label{long}
Let $\ell\ge z$ and $0\le e<b^\ell$. Put $j=n\bmod k$ and $D=jb^\ell+e$. Then $nb^\ell+e\in T$ if and only if $D\bmod m=r$ and $\chi(\lfloor n/k\rfloor)+\chi(\lfloor D/m\rfloor)\equiv R\pmod M$.
\end{lemma}

\begin{proof}
We have $nb^\ell+e=m\,\lfloor n/k\rfloor b^{\ell-z}+D$, and $D<(j+1)b^\ell\le kb^\ell=mb^{\ell-z}$. Apply Lemma~\ref{split}.
\end{proof}

Thus the long suffixes in $Q(n)$ depend only on the pair $\kappa(n)=(n\bmod k,\ \chi(\lfloor n/k\rfloor))$, which takes at most $kM$ values.

\begin{lemma}\label{alpha}
Let $\alpha\le z$ and suppose $P_\alpha(n)$. Then for $\ell\ge\alpha$ and $0\le e<b^\ell$, with $D=\rho_\alpha b^\ell+e$,
\[
nb^\ell+e\in T\iff D\bmod m=r\ \text{ and }\ R+\chi(\lfloor D/m\rfloor)\equiv R\pmod M ,
\]
i.e., $D\bmod m=r$ and $\chi(\lfloor D/m\rfloor)=0$. In particular this condition does not depend on $n$.
\end{lemma}

\begin{proof}
By \eqref{memT}, $P_\alpha(n)$ means $nb^\alpha+(r\bmod b^\alpha)=mY+r$ for some $Y$ with $\chi(Y)=R$. Since $r=\rho_\alpha b^\alpha+(r\bmod b^\alpha)$, this gives $nb^\alpha=mY+\rho_\alpha b^\alpha$ and hence $nb^\ell+e=m\,Yb^{\ell-\alpha}+D$. From $r<m=kb^{z-\alpha}\cdot b^\alpha$ we get $\rho_\alpha<kb^{z-\alpha}$, so $D<(\rho_\alpha+1)b^\ell\le mb^{\ell-\alpha}$. Apply Lemma~\ref{split}.
\end{proof}

\begin{lemma}\label{modP}
If $\beta\le z$ and $P_\beta(n)$, then $n\bmod (kb^{z-\beta})=\rho_\beta$.
\end{lemma}

\begin{proof}
Put $K=kb^{z-\beta}$, so $m=Kb^\beta$, and write $n=Kt+n'$ with $n'=n\bmod K$. Then $nb^\beta+(r\bmod b^\beta)=mt+\bigl(n'b^\beta+(r\bmod b^\beta)\bigr)$, and the bracket is less than $m$. So $P_\beta(n)$ forces $n'b^\beta+(r\bmod b^\beta)=r=\rho_\beta b^\beta+(r\bmod b^\beta)$, that is, $n'=\rho_\beta$.
\end{proof}

\paragraph{Upper bound.} Define the class of $n$ as follows. If $P_\alpha(n)$ holds for some $\alpha<z$, the class is the least such $\alpha$. Otherwise the class is the pair $\kappa(n)$. There are at most $z+kM$ classes. We claim that $n$ and $n'$ in the same class have the same quotient. Let $v$ be a word of length $\ell$ and value $e$.
\begin{itemize}
\item Suppose both have class $\alpha<z$. If $\ell<\alpha$ and $nb^\ell+e\in T$, then Lemma~\ref{short} gives $P_\ell(n)$ with $\ell<\alpha$, which contradicts the minimality of $\alpha$. So neither quotient contains $v$. If $\ell\ge\alpha$, Lemma~\ref{alpha} applies to both $n$ and $n'$ with the same right-hand side.
\item Suppose both have class $\kappa(n)=\kappa(n')$. If $\ell<z$, Lemma~\ref{short} shows that neither quotient contains $v$, because no $P_\ell$ with $\ell<z$ holds. If $\ell\ge z$, Lemma~\ref{long} applies with the same pair.
\end{itemize}
Hence $L$ has at most $z+kM$ left quotients.

\paragraph{Representatives.} We need one value of $n$ in each class. Both constructions rely on a counting lemma.

\begin{lemma}\label{avoid}
Let $s\ge0$, $K\ge1$, $o\ge0$, and let $(t_\beta)_{\beta<s}$ be any integers. There is $\tau<b^s$ with $K\,(\tau\bmod b^{s-\beta})+o\ne t_\beta$ for every $\beta<s$.
\end{lemma}

\begin{proof}
For fixed $\beta$, every bad $\tau<b^s$ has the same residue modulo $b^{s-\beta}$, so there are at most $b^\beta$ of them. Since $\sum_{\beta<s}b^\beta<b^s$, some $\tau<b^s$ is not bad for any $\beta$.
\end{proof}

We also use that every residue of $\chi$ is easy to attain: if $\tau<b^s$ and $x<M$, then $\chi(Ab^s+\tau)=x$ for $A$ the number whose base-$b$ expansion consists of $t$ copies of the digit $c$, where $0\le t<M$ satisfies $t\equiv x-\chi(\tau)\pmod M$ (for $t=0$ this means $A=0$). This follows from Lemma~\ref{block} and $\chi(A)=t\bmod M$. Finally, if $o<K$ and $B\ge1$, then
\begin{equation}\label{modadd}
(KY+o)\bmod KB=K\,(Y\bmod B)+o .
\end{equation}

\emph{Class $(j,x)$, with $j<k$ and $x<M$.} Take $\tau<b^z$ from Lemma~\ref{avoid} with $s=z$, $K=k$, $o=j$ and $t_\beta=\rho_\beta$. Choose $A$ with $\chi(Ab^z+\tau)=x$, and put $n=k(Ab^z+\tau)+j$. Then $\kappa(n)=(j,x)$. If $P_\beta(n)$ held for some $\beta<z$, Lemma~\ref{modP} and \eqref{modadd} would give $k(\tau\bmod b^{z-\beta})+j=\rho_\beta$, which is excluded. So $n$ has class $(j,x)$.

\emph{Class $\alpha<z$.} Put $K=kb^{z-\alpha}$ and $o=\rho_\alpha<K$. Take $\tau<b^\alpha$ from Lemma~\ref{avoid} with $s=\alpha$ and $t_\beta=\rho_\beta$. Choose $A$ with $\chi(Y)=R$ for $Y=Ab^\alpha+\tau$, and put $n=KY+\rho_\alpha$. Then $nb^\alpha+(r\bmod b^\alpha)=mY+r\in T$, so $P_\alpha(n)$ holds. For $\beta<\alpha$, $kb^{z-\beta}=Kb^{\alpha-\beta}$. So $P_\beta(n)$ would give, by Lemma~\ref{modP} and \eqref{modadd}, $K(\tau\bmod b^{\alpha-\beta})+\rho_\alpha=\rho_\beta$, which is excluded. So $n$ has class $\alpha$.

\paragraph{Lower bound.} Let $n_i$ be the representative of class $i$. We show that the quotients $Q(n_i)$ are pairwise distinct.
\begin{itemize}
\item Classes $\alpha$ and $i\ne\alpha$, where $i$ is either a class $\alpha'>\alpha$ or a pair. The word of length $\alpha$ and value $r\bmod b^\alpha$ lies in $Q(n_\alpha)$, since $P_\alpha(n_\alpha)$ holds. It does not lie in $Q(n_i)$, since $P_\alpha(n_i)$ fails.
\item Classes $(j,x)$ and $(j',x')$. We first find $s\ge m$ and $u<b^s$ with
\begin{equation}\label{sep}
(jb^s+u)\bmod m=r\quad\text{and}\quad x+\chi(\lfloor (jb^s+u)/m\rfloor)\equiv R\pmod M .
\end{equation}
Let $s=2mb^M+2m$ and $S=b^s>s$. Pick $\lambda$ with $jS\le m\lambda<jS+m$. Pick $A$ with $\lambda\le Ab^M<\lambda+b^M$, let $\tau$ be the number written with $t$ copies of the digit $c$, where $t<M$ and $t\equiv R-x-\chi(A)\pmod M$, and put $d=Ab^M+\tau$. Then $\tau<b^M$, so $\lambda\le d<\lambda+2b^M$ and, by Lemma~\ref{block}, $\chi(d)\equiv R-x\pmod M$. Put $u=md+r-jS$; then $0\le u<S$ and $jS+u=md+r$, which gives \eqref{sep}. Since $s\ge m>z$, Lemma~\ref{long} shows that the word of length $s$ and value $u$ lies in $Q(n_{(j,x)})$. If it also lay in $Q(n_{(j',x')})$, then $j'b^s+u\equiv r\equiv jb^s+u\pmod m$. Reducing modulo $k$ and using $\gcd(k,b)=1$ gives $j=j'$, and then \eqref{sep} for both pairs gives $x=x'$.
\end{itemize}
So $L$ has at least $z+kM$ distinct left quotients, and Theorem~\ref{main} follows.

\begin{remark}
The proof shows more than the count. The quotients of $L$ are of two kinds. One kind is indexed by $\alpha<z$, the least length of an accepted short suffix. The other kind is indexed by the pair $(n\bmod k,\ \chi(\lfloor n/k\rfloor))$. The second kind is the ``periodic part'' of size $kM$, and the first kind is the $z$ extra states that read the last $z$ digits of $r$.
\end{remark}

\section{Proof of Proposition~\ref{counter}}\label{sec:counter}

(a) Let $L=\val_2^{-1}(X_{2,0,2,0})$. The words $\varepsilon$, $1$ and $10$ have pairwise distinct quotients. The empty word lies in $\varepsilon^{-1}L$, since $\rep_2(0)=\varepsilon$ has no zero, and in $1^{-1}L$, since $\rep_2(1)=1$. It does not lie in $(10)^{-1}L$, since $\rep_2(2)=10$ has one zero. The word $0$ lies in $\varepsilon^{-1}L$, since its value is $0$. It does not lie in $1^{-1}L$, since $\val_2(10)=2$. Hence $\sco_2(X_{2,0,2,0})\ge3$.

(b) Let $L=\val_4^{-1}(2X_{4,1,2,0})$, so $N\in 2X_{4,1,2,0}$ iff $N$ is even and $\rep_4(N/2)$ contains an even number of digits $1$. Take the prefixes $\varepsilon,1,2,3$, with values $n=0,1,2,3$, and the suffixes $\varepsilon$, $0$, $2$. The suffix $v$ lies in the quotient of $n$ iff $4^{|v|}n+\val_4(v)\in 2X_{4,1,2,0}$:
\[
\begin{array}{c|ccc}
n & \varepsilon & 0 & 2\\\hline
0 & 0\ \in & 0\ \in & 2\ \notin\\
1 & 1\ \notin & 4\ \in & 6\ \in\\
2 & 2\ \notin & 8\ \notin & 10\ \in\\
3 & 3\ \notin & 12\ \notin & 14\ \notin
\end{array}
\]
The numbers $4/2=2=(2)_4$, $6/2=3=(3)_4$ and $10/2=5=(11)_4$ have an even number of digits $1$, while $2/2=1$, $8/2=4=(10)_4$, $12/2=6=(12)_4$ and $14/2=7=(13)_4$ have an odd number. The four rows are distinct, so $\sco_4(2X_{4,1,2,0})\ge4$.

\section{Formalization}\label{sec:lean}

The results are formalized in Lean~4 (toolchain \texttt{v4.36.0}) with Mathlib (tag \texttt{v4.36.0}) \cite{lean,mathlib}, in the files \path{Proofs/EJC_28_3_P12.lean}, \path{Proofs/EJC_28_3_P12_Main.lean} and\\ \path{Proofs/EJC_28_3_P12_General.lean} of the public repository\\ \url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit \texttt{d528855}. Words are lists over \texttt{Fin b}, values are read with the most significant digit first, and \texttt{Nat.digits} gives the expansion of a number with the least significant digit first and no leading zeros, with \texttt{Nat.digits b 0 = []}. The state complexity is the number of distinct left quotients.
{\small\ttfamily
def val (b : $\mathbb N$) (w : List (Fin b)) : $\mathbb N$ := w.foldl (fun a d => a * b + d) 0\par
def X (b c M R : $\mathbb N$) : Set $\mathbb N$ := \{n | (Nat.digits b n).count c \% M = R\}\par
def L (b c M R m r : $\mathbb N$) : Set (List (Fin b)) :=\par
\hspace*{2em}\{w | $\exists$ n $\in$ X b c M R, val b w = m * n + r\}\par
noncomputable def sc \{b : $\mathbb N$\} (L : Set (List (Fin b))) : $\mathbb N$ :=\par
\hspace*{2em}Nat.card (Set.range fun w : List (Fin b) => \{v : List (Fin b) | w ++ v $\in$ L\})\par
\par
theorem sc\_eq (b c M R k z r : $\mathbb N$) (hb : 2 $\le$ b) (hc0 : 0 < c) (hcb : c < b)\par
\hspace*{2em}(hM : 2 $\le$ M) (hR : R < M) (hk : 0 < k) (hkb : Nat.Coprime k b)\par
\hspace*{2em}(hr : r < k * b \^ z) :\par
\hspace*{2em}sc (L b c M R (k * b \^ z) r) = M * k + z\par
theorem conjecture\_prime\_base (q c M R m r : $\mathbb N$) (hq : q.Prime) (hc0 : 0 < c)\par
\hspace*{2em}(hcq : c < q) (hM : 2 $\le$ M) (hR : R < M) (hm : 0 < m) (hr : r < m) :\par
\hspace*{2em}sc (L q c M R m r) = M * (m / q \^ (m.factorization q)) + m.factorization q\par
theorem conjecture\_prime\_power\_of\_dvd (q p c M R k z r : $\mathbb N$) (hq : q.Prime)\par
\hspace*{2em}(hp : 0 < p) (hpz : p $\mid$ z) (hc0 : 0 < c) (hcb : c < q \^ p) (hM : 2 $\le$ M)\par
\hspace*{2em}(hR : R < M) (hk : 0 < k) (hkq : Nat.Coprime k q) (hr : r < k * q \^ z) :\par
\hspace*{2em}sc (L (q \^ p) c M R (k * q \^ z) r) = M * k + (z + p - 1) / p\par
theorem counterexample\_zero\_digit : sc (L 2 0 2 0 1 0) $\ne$ 2 * 1 + 0\par
theorem counterexample\_prime\_power : sc (L 4 1 2 0 2 0) $\ne$ 2 * 1 + 1\par
}
\texttt{Nat.card} of an infinite set is $0$, so the equalities with the positive right-hand side $Mk+z$ also show that the set of quotients is finite. The proof of \texttt{sc\_eq} follows Section~\ref{sec:proof}. In the formalization, Lemma~\ref{avoid} is proved for $t_\beta\in\mathbb N$, which covers all applications below. Lemma~\ref{avoid} is proved by bounding the cardinality of a finite union. The file \path{Proofs/Check/EJC_28_3_P12.lean} runs \texttt{\#print axioms} on the five theorems; each prints \texttt{[propext, Classical.choice, Quot.sound]}. The files contain no \texttt{sorry} and no \texttt{native\_decide}; the finite checks in the counterexamples use \texttt{decide +kernel}.

\section*{Acknowledgement}

This note and the accompanying Lean formalization were produced with the assistance of Claude (Anthropic), an AI system, under the author's direction; every theorem stated above is checked by the Lean kernel.

\end{document}